\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventy-sixth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\Prb}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\kk}{\mathcal K}
\newcommand{\Q}{\mathbb Q}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf 1}

\newcommand{\argmax}{\operatorname*{arg\,max}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\allowdisplaybreaks[1]
\hypersetup{pdftitle={CGI 76 — How Many Whole Colors Can a Tverberg Partition Lose With and Without the Color Constraint?}}
\title[CGI 76 --- Whole-color deletions in Tverberg partitions]{CGI 76 --- How Many Whole Colors Can a\\ Tverberg Partition Lose With and Without\\ the Color Constraint?}
\begin{document}
\begin{abstract}
Given \(N\) color classes of \(r\) points in \(\R^d\), assign
one point of each color to each of \(r\) parts. The depth of an
assignment is the smallest number of whole colors whose removal
makes the convex hulls of the parts have empty intersection.
For fixed \(r>d+1\), we determine the linear term in the worst
possible optimal depth and give polylogarithmic bounds on the
loss from this term. The loss is bounded when \(d+1\) divides \(r\).
For \(r=m(d+1)+1\) and \(d\ge2\), apart from four points per color
in the plane, it has order \((\log N)^{d-1/2}\).
For \(r=B(d+1)-1\) and \(d\ge3\) the loss has order \(\log N\).
If the parts may contain repeated colors, even with
equal part sizes, the leading coefficient increases strictly
in both families and in every dimension when
\(d+1<r\le 2(d+1)\).
The proof uses a common reference simplex
for the queries that require full-dimensional comparisons.
For the lower bounds we encode anchored boxes and
three permutations by differences of deletion counts.
\end{abstract}
\maketitle

\section{The depth of a colorful partition}\label{sec:main}
Consider \(N\) colors of points in three dimensions. Put one point
of each color in each part, then keep the partition fixed. How many
whole colors can an adversary delete while the remaining
convex hulls still have a common point? The point may change after
deletion. For each configuration, maximize the minimum number of
deletions that destroy the intersection by choosing the partition.
Let \(D\) be the smallest such optimum over configurations.
The guaranteed number of deletions is \(D-1\).

With five or eight points per color, the coefficients of the
linear terms differ by just \(1/140\). The losses from these terms
behave differently.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Points per color & Hitting permutations & Main term \(qN\) & Loss \(qN-D\)\\
\midrule
\(5\) & \(78/120\) & \(13N/20\) & \(\Theta((\log N)^{5/2})\)\\
\(8\) & \(26{,}496/40{,}320\) & \(23N/35\) & \(O(1)\)\\
\bottomrule
\end{tabular}
\end{center}
The fractions count permutations hitting at least one mark in
the balanced arrays below. For \(N=1{,}400\) the two main terms
are \(910\) and \(920\). These are benchmarks. In fact, the finite
upper bounds in Theorem~\ref{thm:loss} give \(D-1\le908\)
and \(D-1\le919\), respectively.

\subsection{Definitions}
Let \(d\ge1,\ h=d+1,\ r>h\) be fixed. Each of \(N\ge1\)
colors consists of \(r\) indexed points in \(\R^d\).
Coincident positions are allowed. A colorful partition is a
choice of one bijection from each class to the \(r\) labeled
parts. For a configuration \(X\) and a partition \(\pi\),
let \(D(X,\pi)\) be the minimum number of colors whose
deletion leaves the convex hulls of the \(r\) parts with
empty intersection. The empty set has empty convex hull.
Set
\[
 D(N,r,d)=\min_X\max_\pi D(X,\pi).
\]
The guaranteed tolerance equals \(D(N,r,d)-1\), with value
\(-1\) if failure is possible before any deletion.

Write \(r=mh+k\) with \(0\le k<h\). Put \(a^*=(m+1,\ldots,
m+1,m,\ldots,m)\) with \(k\) entries equal to \(m+1\)
and \(h-k\) entries equal to \(m\). In a square array of
order \(r\), mark one cell in every column, with row totals
\(a^*\) and \(r-h\) additional zero rows. Define \(q=q(r,d)\)
to be the probability that a uniform random permutation hits
at least one mark. Inclusion and exclusion give
\begin{equation}\label{eq:q}
  q=\sum_{j=1}^h(-1)^{j+1}\frac{e_j(a^*)}{(r)_j},\qquad
        (r)_j=r(r-1)\cdots(r-j+1),
\end{equation}
where \(e_j\) is the \(j\)-th elementary symmetric polynomial.
The loss is \(G=qN-D(N,r,d)\). Write \(L=1+\log(2N)\).
For \(k>0\) set
\[
                   s=h-k=h(m+1)-r.
\]
This is the number of vacant places when all \(h\) rows have
capacity \(m+1\).

\begin{thm}\label{thm:loss}
For every \(N\) some configuration \(X\) in general position
satisfies
\[
    \max_\pi D(X,\pi)\le
      \begin{cases}
       \lfloor qN\rfloor & k=0,\\
       \lceil qN\rceil-1 & k>0 .
      \end{cases}
\]
For fixed \(r>d+1\) the following bounds hold. The constants
depend only on \(r,d\), and positive lower bounds apply for
all sufficiently large \(N\).
\begin{equation}\label{eq:bounds}
\begin{array}{ll}
 d=1\ \text{or}\ k=0 & 0\le G\le C,\\[2pt]
 d\ge2,\ k=1,\ (d,r)\ne(2,4)
              & cL^{d-1/2}\le G\le C L^{d-1/2},\\[2pt]
 (d,r)=(2,4) & cL^{3/2}\le G\le C L^{5/2},\\[2pt]
 d\ge2,\ 2\le k\le h-2 & cL^{s-1/2}\le G\le C L^s,\\[2pt]
 d\ge3,\ k=h-1 & cL\le G\le C L,\\[2pt]
 d=2,\ k=2 & 0<G\le C L .
\end{array}
\end{equation}
The configurations giving the positive lower bounds on \(G\)
may also be chosen in general position.
\end{thm}

\begin{thm}\label{thm:unrestricted}
Allow arbitrary assignments of points to parts, keeping
the whole-color deletion rule. For each fixed \(r,d\)
the worst optimal depth is
\(\theta N+O_{r,d}(\sqrt{NL})\), with the same coefficient
\(\theta\) if each part must have size \(N\). One has
\[
    \theta>q\quad\text{if}\quad
     m=1\quad\text{or}\quad k\in\{0,1,h-1\}.
\]
In particular the inequality holds for all admissible \(r\)
in dimensions one and two. On the line the depth is
\[
          \left(1-\frac{\lfloor r^2/4\rfloor}{r^2}\right)N
                      +O_r(L).
\]
\end{thm}

For example, on the line with three points of each color,
the leading coefficients are \(2/3\) for colorful partitions
and \(7/9\) for unrestricted partitions. Thus in the ranges
of strict inequality in Theorem~\ref{thm:unrestricted},
every sufficiently large configuration admits a partition
surviving even \(\lceil qN\rceil\) whole-color deletions
if the bijection rule is dropped.

\subsection{The problem and the methods}
Sarkar and Sober\'on \cite[Theorems 5.3 and 5.5]{SS} identified
the balanced hit probability and proved a colorful tolerance
guarantee \(qN-O_{r,d}(\sqrt{N\log N})\) for \(r>d+1\).
Their closing question asks about destroying an intersection
by deleting \(qN\) colors. The finite construction below
answers the question for colorful partitions. Theorem~\ref{thm:unrestricted} gives a negative answer
to its unrestricted reading in the indicated ranges.
We take \(q\) to be the hit probability as defined after
Theorem~5.3 of the cited preprint. In the divisible case the
alternating sum there starting at index zero counts avoidance,
so its value is \(1-q\). Our upper bound uses at most
\(\lfloor qN\rfloor\) deletions. Further deletions preserve
failure. The same test geometry applies to both problems. Allowing a single
pair of equal-colored points to enter one part changes the
one-color optimization in Section~\ref{sec:game}.

Kim, Lopez, Seo and Sober\'on \cite[pp.~20--21]{KLSS} ask
about error terms for whole-class deletion in the topological
setting. Our proof uses affine separation and ordinary convex
hulls. Lopez and Sober\'on \cite{LS} consider tolerance under
individual point deletions. Both the admissible partitions and
the unit of deletion enter the estimates here.

The proof uses the tensor representation of a Tverberg
partition and a finite family of halfspace tests. A color at
minimum hit probability has rigid row counts. If there are
no vacant places, every such test with a given reference
simplex has the same assignment of points to rows on that
color. For \(s>0\), we show that the number of simultaneous
comparison equalities, counted with their point labels, is at
most \(s\). An inclusion--exclusion formula on a union of
polyhedra reduces the relevant indicators to products of at
most \(s\) threshold tests.

For \(k=1\) outside the planar four-point exception, a point
that can win every row fixes the grouping of all other points
in its color. This leads to a single order
of the columns used for the most expensive comparisons.
We can then use Banaszczyk's signed partial sums
\cite{Ban} and Nikolov's prefix method \cite{Nik}.
For the general bound we give a rounding argument based
on the covariance method of Bansal \cite{Bansal}. In the
opposite direction a box count is represented by a difference
of two tests with the same mean. For \(s\ge2\) the box estimate follows from
Lei's ternary counting theorem \cite[Proposition~5.2]{Lei}.
We give a second derivation using Wei \cite{Wei} and Wengiel
\cite{Wengiel}, as well as a self-contained argument losing
one half in the logarithmic exponent. With one vacancy we
use three permutations and an alternating sum over part
labels. That lower bound uses no box discrepancy estimate.

\section{The geometric tests}\label{sec:tests}

\subsection{A halfspace description of depth}
Let \(v_1,\ldots,v_r\in\R^{r-1}\) be the vertices of a
centered simplex. Their only linear relation up to scaling
is \(\sum_i v_i=0\). Replace a point \(x\) assigned to part
\(i\) by \(v_i\otimes(x,1)\).
The origin is in the convex hull of these vectors exactly
when the parts have intersecting convex hulls.
Indeed, a convex combination equal to zero has the same
weighted sum of augmented points in each part, with last
coordinate \(1/r\). Normalization gives a common point.
Conversely, divide the convex weights of a common point
in each part by \(r\). This is the standard tensor argument
of Sarkaria \cite{Sarkaria}.

A linear functional on the tensor space gives affine functions
\(f_i(x)\) with \(\sum_i f_i=0\), and every such tuple occurs.
A test hits a color if some point assigned to part \(i\)
satisfies \(f_i(x)\ge0\). Deleting all hit colors destroys
the intersection, since every remaining vector is on the
strictly negative side. Conversely, a deletion that destroys
the intersection yields a strictly separating functional on
the remaining vectors. All colors hit by it have been deleted.
If nothing remains, any test suffices. Thus
\begin{equation}\label{eq:dual}
          D(X,\pi)=\min_{\sum f_i=0}
                 \#\{\text{colors hit by the test}\}.
\end{equation}

For a lower bound on depth, add the same small positive number
to all \(f_i\), making the nonnegative entries positive and
preserving the negative signs on the finite sample. The
constant function one is now a positive combination of the
shifted functions. A conic combination in the \(h\)-dimensional
space of affine functions needs at most \(h\) terms. Indeed,
subtract a maximal multiple of a dependence with some positive
entry from the coefficients until a coefficient vanishes,
and repeat. Absorbing the positive coefficients gives at most
\(h\) functions \(F_i\), with distinct part labels, satisfying
\begin{equation}\label{eq:reduced}
   \sum_i F_i=1,\qquad F_i(x)\ne0\quad\text{at all sample points}.
\end{equation}
Only positive cells on these retained rows count as hits.
Each point has at least one such cell. Every retained hit is
a hit in the original test.

Call a sign table in \eqref{eq:reduced} a \emph{query} and
fix one representative per table. Use local indices for its
rows and retain the injection of row indices into part labels.
On any \(n\) colors the number of distinct restrictions is at
most \(C(n+1)^A\). To see this, choose the row labels and use
the chambers of the arrangement of \(rn\) hyperplanes in
affine coefficient space for each row. The usual recurrence
obtained by adding one hyperplane at a time gives at most
\(\sum_{i=0}^h\binom{rn}{i}\) chambers for one row.

\subsection{The hit probability and equality}
\begin{lem}\label{lem:tight}
A uniform random permutation hits a given color with probability
at least \(q\). At equality each point has exactly one positive
cell, and the row counts are \(a^*\) up to order, with one
additional possibility \((2,2,0)\) when \((d,r)=(2,4)\).
Every other color has hit probability at least \(q+1/r!\).
\end{lem}
\begin{proof}
Keep one positive mark per column and pad to \(h\) rows with
empty rows as needed. For row counts \(a\), the hit probability
is the expression \(P(a)\) on the right of \eqref{eq:q} with
\(a^*\) replaced by \(a\). Specifying \(j\) marked rows and
one mark in each specifies \(j\) distinct columns, which proves
the formula.

Let \(u\) and \(v\) be the largest and smallest row counts,
\(u\ge v+2\), and let \(a'\) consist of the others.
Replacing them by \(u-1,v+1\) changes \(P\) by
\[
 -\frac{u-v-1}{r(r-1)}
      \sum_{j=0}^{h-2}\frac{(-1)^j e_j(a')}{(r-2)_j}.
\]
Here \((r-2)_0=1\). The sum is an avoidance probability on
\(r-2\) rows and columns, with the stated counts of forbidden
cells and the other columns unrestricted. It is nonnegative.
A square array with at most one forbidden cell per column
admits an avoiding permutation unless every column forbids
the same row. Indeed any proper nonempty subset of columns
has at least as many allowed neighbors as its size, and the
full set fails Hall's condition only in the stated case.
A zero change therefore requires \(u+v=2\), \(u=2,v=0\)
and a third row of size \(r-2\le2\). Since \(r>h\ge2\)
this gives precisely the claimed exception. Balancing proves
the minimum and the classification for single marks.

Suppose an additional positive cell remains in a minimum table.
Assign its column to that row. For \(r\ge4\) no remaining row
has more than \(r-2\) original marks, even in the exceptional
case. The other \(r-1\) columns can avoid all original marks
by the same matching test. For \(r=3\), the two counts are
\(2,1\). Switching the chosen mark must still be balanced,
so the extra cell comes from a column marked in the larger
row. Removing this column leaves counts \(1,1\) before the
assigned row is removed, and the matching test again applies.
This permutation contributes an extra hit, a contradiction.
The last bound follows by counting permutations.
\end{proof}

For a fixed query we call a color \emph{tight} at equality
and \emph{slack} otherwise. Write \(b\) for its number of slack
colors and \(K=r!\). The uniform mean number of hits is at
least \(qN+b/K\). Both \(b\) and tightness refer to the retained
query.

\begin{prop}\label{prop:finite}
For every \(N\), \(D(N,r,d)\le\lfloor qN\rfloor\).
\end{prop}
\begin{proof}
Take a simplex with barycentric coordinates
\(\lambda_1,\ldots,\lambda_h\). Place \(a_i^*\) points of
each color near its \(i\)-th vertex so that every point off
cluster \(i\) satisfies \(\lambda_i<1/h\). General position
is possible. After any colorful partition, choose a uniform
injection \(\sigma:[h]\to[r]\), the same for all colors.
Delete every color for which some point of cluster \(i\)
lies in part \(\sigma(i)\). The expected deletion count is
\(qN\), since the injection extends to a uniform permutation.
If a common point remained, each of its \(h\) coordinates
would be less than \(1/h\). Their sum is one, a contradiction.
Some injection has deletion count at most \(\lfloor qN\rfloor\).
\end{proof}

\section{Allowing a color to occur twice in a part}\label{sec:game}

The concluding question in \cite[p.~12]{SS} refers to any
Tverberg partition. The preceding tolerance theorem requires
a colorful partition. We analyze the quantifier over all
partitions separately. We still delete entire original colors.
Write \(D_{\rm all}\) for the corresponding optimum with the same
order of quantifiers as \(D\), and \(D_{\rm eq}\) when all parts
are required to have size \(N\). Thus
\(D\le D_{\rm eq}\le D_{\rm all}\).

\subsection{A one-color game}
Fix \(r\) indexed points \(Y\) and allow any map from the points
to the \(r\) parts. For a zero-sum affine test \(f\) as in
\eqref{eq:dual}, write \(H_f(\pi)\) for the hit indicator
of the map \(\pi\). Set
\[
    v(Y)=\max_\mu\min_f\E_{\pi\sim\mu}H_f(\pi),\qquad
    \theta=\min_Y v(Y),
\]
where \(\mu\) ranges over probability distributions on the
\(r^r\) maps. The game depends only on a family of binary
tables of order \(r\). Consequently only finitely many games
occur, all extrema exist, and \(\theta\) is rational by linear
programming.

\begin{prop}\label{prop:game}
For fixed \(r,d\),
\[
 \theta N-O_{r,d}(\sqrt{NL})\le D_{\rm eq}(N,r,d)
    \le D_{\rm all}(N,r,d)\le\lfloor\theta N\rfloor,
 \qquad
 q\le\theta\le 1-\prod_{i=1}^h(1-a_i^*/r).
\]
\end{prop}
\begin{proof}
Repeat a minimizing \(Y\) for all \(N\) colors. The empirical
distribution of the chosen maps admits a test with at most
\(\theta N\) hits. Strictly negative entries remain negative
under a small perturbation. Taking one witness per partition
allows general position.

Conversely, choose the maximizing distributions for the given
colors, symmetrized by uniformly permuting the part labels.
The family of tests is invariant under such permutations,
so every expected hit count is at least \(\theta N\).
Draw the maps independently. The number of simultaneous
test tables is polynomial in \(N\), by the arrangement
argument of Section~\ref{sec:tests}. One may shift all
functions slightly upward to count nonnegative cells as
positive cells in that argument. Each part has expected
size \(N\), with independent contributions in \([0,r]\).
Hoeffding's inequality \cite{Hoeffding} and a union bound give
a choice with all hit counts at least
\(\theta N-O(\sqrt{NL})\) and all part sizes within
\(O(\sqrt{NL})\) of \(N\). Move \(O(\sqrt{NL})\) points from
oversized to undersized parts. Each move changes the hit
count of any test by at most one. Formula \eqref{eq:dual}
applies to arbitrary maps, proving the first assertion.

Uniform bijections give \(v(Y)\ge q\) by the reduction
\eqref{eq:reduced} and Lemma~\ref{lem:tight}.
For the upper bound use \(a_i^*\) copies of each simplex
vertex. Choose a part independently and uniformly for
each vertex, allowing repeated choices. Check whether the
chosen part contains a point of that vertex. For any map
the probability that at least one check succeeds is at most
\(1-\prod_i(1-a_i^*/r)\).
These checks dominate a zero-sum affine test. Give each part the sum of the
functions \(\lambda_i-1/h\) for its assigned vertices, adding
a small negative constant to every unused part and compensating
equally on the used parts. At a vertex outside a used part's
list the sum remains strictly negative. If there are no
unused parts no adjustment is needed. Averaging first over
the maps and then over the choices proves the bound.
\end{proof}

\subsection{Coalescing a pair of points}
Consider only the finitely many reduced queries on \(Y\).
Start with a uniform bijection. For two specified points,
send the second to the part of the first, leaving its former
part empty. Call this operation a merge.

Suppose first that a tight query marks the two points in
different rows \(i,j\). Condition on the parts of all other
points. If these have already hit the table there is no
change. Otherwise, when both target parts are free, the
conditional hit probability increases from \(1/2\) to one.
If only one or neither is free it stays the same.
Writing \(A_{ij}\) for the probability of avoiding all
remaining marks in a uniform matching with those two
rows and columns removed, the gain is
\begin{equation}\label{eq:gain}
                        \frac{A_{ij}}{r(r-1)} .
\end{equation}
For two points marked in the same row \(i\) the loss is
\(F_i/r\), where \(F_i\) is the avoidance probability after
deleting that row and one of the two columns. Indeed the
lost event is that only the second point hit the table.
These probabilities are independent of the orientation
of the merge.

\begin{lem}\label{lem:pair}
Suppose \(m\ge2\) and \(k\in\{0,1,h-1\}\). On \(Y\) there are
two points that lie in different rows in every tight query.
\end{lem}
\begin{proof}
The claim is immediate in the absence of tight queries.
Any two tight partitions into rows admit a matching of
rows sharing a point. For \(k=0,1\), the \(lm\) or more points
of any \(l\) old rows cannot fit into \(l-1\) new rows, whose
capacity is at most \((l-1)m+1\). For \(k=h-1\), compare
\(l(m+1)-1\) with \((l-1)(m+1)\). These are Hall's
inequalities.

Align matched rows, selecting a shared point in each.
This gives the common simplex of Lemma~\ref{lem:winner}.
In fact the lemma needs only the matrix \(M\) constructed
from the shared points, with negative off-diagonal entries
and column sums one. Each strict winner in this representation
is the sole positive row of its point.
Direct an edge \(i\to j\) for each point changing rows.
Writing \(u,u'\) for the two parameters, every edge satisfies
\(u'_j-u_j>u'_i-u_i\). This multigraph is acyclic. Its net
outflows are the old row counts minus the new ones.
Thus there are no moves when all counts agree. In the other
cases there is one source of one unit and one sink of one
unit. Following the integral flow gives a single simple
directed path, since any leftover circulation would contain
a cycle. In particular the bipartite graph of nonempty
intersections of the two partitions has no four-cycle.
It consists of the matching and the edges of this path.

Fix an initial partition. For \(k=0\) any points from different
rows work. For \(k=1\) choose the old heavy row \(R\) and any
point \(y\) outside it. The row \(R\) can only lose one point
or stay fixed. If two different points \(x,x'\in R\) could
each join \(y\), compare two partitions realizing these joins.
Their retained \(R\)-groups have at least \(m-1\) common
points. Together with \(x,x'\) and \(y\) a common point gives
a four-cycle between the retained groups and the groups
containing \(y\), a contradiction.

For \(k=h-1\) take \(y\) in the old light row and \(R\) any
old heavy row. The light row can only gain one point or
stay fixed. Any join of \(x\in R\) to \(y\) therefore moves
\(x\) out of \(R\). In each comparison \(R\) loses at most
one old point, even if it gains another. Two different
possible joins again give the same forbidden four-cycle.
In both cases at most one point of \(R\) can join \(y\).
\end{proof}

For this pair \(A_{ij}>0\) since both marked rows have at
least two points. After removing the two rows and columns
there are unrestricted columns and the avoiding matching
exists. We deal separately with small rows.

\begin{lem}\label{lem:single}
When \(m=1\), a uniformly chosen pair gives a strictly positive
mean gain on every tight query.
\end{lem}
\begin{proof}
Write \(t=k\) for the number of double rows and \(l=h-k\)
for the number of single rows. Put \(A,B,C\) for \(A_{ij}\)
when the two row sizes are respectively \(2,2\), \(2,1\)
and \(1,1\). Write \(F\) for \(F_i\) on a double row.
Omit terms with zero multiplicity. By \eqref{eq:gain} the
mean gain multiplied by \(r(r-1)\binom r2\) is
\[
       2t(t-1)A+2tlB+\binom l2 C-(r-1)t F .
\]
To compute \(F\), expose the column assigned to one single
row in its remaining array of order \(r-1\). Its own
column is forbidden. Of the others one is unrestricted,
\(2(t-1)\) belong to double rows and \(l-1\) to other single
rows. In the first two cases the subsequent avoidance
probabilities are \(B\) and \(A\), respectively. In the
last case the probability is \(2B-C\). Indeed the last
array has \(t-1\) double rows and \(l-2\) single rows with
one more row forbidding zero columns. Changing its number
of restrictions to one and two gives \(B\) and \(C\).
Avoidance is affine in this number by inclusion and exclusion.
Consequently
\[
     (r-1)F=B+2(t-1)A+(l-1)(2B-C).
\]
The scaled gain reduces to
\[
                 tB+\left(t(l-1)+\binom l2\right) C>0 ,
\]
since \(B>0\) by the unrestricted column of the deleted
double row. For the exceptional \(2,2,0\) pattern the
scaled gain is \(4-6/3=2\), from \(A=1,F=1/3\).
\end{proof}

\begin{ex}
With row sizes \(4,4\), merging an indiscriminate uniform
pair changes the hit probability by \(-5/392\).
Indeed each of the 16 cross pairs gains \(1/56\), while
each of the 12 within-row pairs loses \((3/7)/8\).
Dividing the total change by 28 gives the stated decrease.
This explains the need to select the pair in
Lemma~\ref{lem:pair}.
\end{ex}

\begin{proof}[Proof of Theorem~\ref{thm:unrestricted}, strict inequality]
For each \(Y\) use the merge in Lemma~\ref{lem:pair} or
Lemma~\ref{lem:single} with probability \(1/(2K)\) and use
the original bijection otherwise. A tight query gains at
least \(1/(2K^2\binom r2)\) by integrality of the experiment
conditional on a merge. A slack query loses at most
\(1/(2K)\) from a mean at least \(q+1/K\).
Every original test dominates some reduced query pointwise,
also for repeated part labels. This proves
\(\theta>q\) uniformly over configurations in the stated
ranges. Proposition~\ref{prop:game} gives the conclusion.
\end{proof}

\subsection{The exact unrestricted leading coefficient on the line}
Write \(s_0=\lfloor r^2/4\rfloor\) and \(t_*=s_0/r\).
In each color order the points along the line. Draw an integer
\(t\) among \(\lfloor t_*\rfloor,\lceil t_*\rceil\) with mean
\(t_*\). Since \(\lceil t_*\rceil\le\lfloor r/2\rfloor\), the
two end blocks are disjoint. Use the same \(t\) labels in the first and last
\(t\) positions, once each in each block. All intermediate
points use distinct new labels. Permute the part labels
uniformly. The probability of using a fixed label is
\(1-t_*/r\).

For a cut after \(a\) points, check one label on the left
and a different one on the right. If there are \(l_1,l_2\)
distinct labels on the two sides, sharing \(b\) labels,
the hit probability given \(t\) is
\[
               \frac{l_1+l_2}{r}
                        -\frac{l_1l_2-b}{r(r-1)}.
\]
For \(t\le a\le r-t\) this equals
\(1-a(r-a)/(r(r-1))+t/(r(r-1))\).
For \(a\le t\) it equals \(1-t/r+at/(r(r-1))\), with
the symmetric formula on the right. At a common endpoint
the formulas agree. The support of \(t\) consists of one integer or
two consecutive integers. Thus for each fixed cut the same
formula applies throughout the support. Taking expectations gives at least
\(1-s_0/r^2\) in all cases. Every zero-sum test dominates
one of these cuts or a check of a single label. Indeed
\eqref{eq:reduced} uses at most two functions, and with
two nonconstant ones the threshold \(F_1=1/2\) separates
a positive choice on each side. Ties can be assigned to
one side. Proposition~\ref{prop:game} gives the matching
upper bound. Corollary~\ref{cor:lineall} below supplies the logarithmic error
in Theorem~\ref{thm:unrestricted}.

\section{Reference simplices and bounded loss}\label{sec:bounded}

\subsection{A finite list of references}
We use the following elementary sampling fact. On a finite
ground set suppose a family has at most \(C(n+1)^A\) traces
on every \(n\)-element subset. For fixed \(\rho>0\), a set of
bounded size meets every member of relative size at least
\(\rho\). Indeed take two independent samples of size \(u\)
with replacement. If the first misses such a set, choose one
it misses. For \(u\) large the second sample has probability
at least \(1/2\) of hitting it at least \(\rho u/2\) times,
by the variance bound for a binomial variable. Alternatively,
split the combined sample uniformly into two equal halves.
A trace containing at least \(\rho u/2\) positions misses
the first half with probability at most \(2^{-\rho u/2}\).
The failure probability of the first sample is therefore at
most \(2C(2u+1)^A2^{-\rho u/2}\), which is below one for
a suitable constant \(u\).

Suppose a query has \(h\) rows. A \emph{reference} consists
of points \(A_i\) satisfying
\[
           F_i(A_i)>0,\qquad F_j(A_i)<0\quad(j\ne i),
\]
with their associated row labels. They need not be input
points. Put \(M_{ij}=F_i(A_j)\). Its columns sum to one and
its off-diagonal entries are negative. In the factorization
\(M=(I-C)D_0\) with \(D_0\) its positive diagonal, \(C\)
is nonnegative with column sums less than one. Thus \(M\)
is invertible and \(w=M^{-1}\one>0\) by the geometric series.
An affine relation on the \(A_i\) would give a dependence
of the columns, so they form a simplex.

\begin{lem}\label{lem:winner}
Let \(\lambda_i(x)\) be the barycentric coordinates of \(x\)
in this simplex. For \(I_x=\{i:\lambda_i(x)>0\}\) and
\(a_{xi}=\log\lambda_i(x)\) on \(I_x\), a query with this
reference admits parameters \(u\in\R^h\) such that
\begin{equation}\label{eq:winner}
           i(x)=\argmax_{i\in I_x}(a_{xi}+u_i)
\end{equation}
is unique at every input point and satisfies \(F_{i(x)}(x)>0\).
For a fixed reference and one color, two strict assignments
with the same row counts coincide point by point.
\end{lem}
\begin{proof}
Take \(u_i=-\log w_i\). For a maximizing row \(i\), let
\(t=\lambda_i(x)/w_i>0\). Since \(\lambda_j(x)\le tw_j\)
for all \(j\), including those outside \(I_x\),
\[
         F_i(x)=(M\lambda(x))_i\ge t(Mw)_i=t.
\]
A small generic perturbation of \(u\) on the finite input
breaks ties using only former maximizers. We can avoid all
pairwise equalities on the eligible rows.
For fixed row counts, the sum of the \(u_i\) over all assigned
points is fixed. A strict assignment uniquely maximizes the
sum of the \(a_{xi}+u_i\), and hence also the sum of the
\(a_{xi}\), among assignments with these counts. This proves
uniqueness.
\end{proof}

Except for the planar four-point case, every tight color
supplies such a reference, one point from each row.
The trace estimate in Section~\ref{sec:tests} applies to
sets of tight colors. Apply the sampling fact with
\(\rho=1/2\), and enumerate all ordered choices of \(h\)
affinely independent points of a sampled color and all
injections of their row labels. This gives a bounded list of
references. Assign one valid reference to each query with at
least \(N/2\) tight colors. A query with fewer tight colors
may be left without a reference.

\subsection{No vacant places}
Suppose \(r=mh\). For each reference and each color predict
the unique balanced assignment in \eqref{eq:winner}, if one
exists. Otherwise use any single-mark assignment with all
row counts equal to \(m\). Classify colors by the tuple of
their predictions for the entire list, indexing their points
from 1 to \(r\). There are at most a constant \(J\) types.
Divide each type into blocks of \(K\) colors and at most one
shorter block. In each block distribute all \(K\) permutations
in random order, using only the required initial segment.
Different blocks are independent.

Every single color has a uniform permutation. For each
reference the predicted number of hits differs from \(qN\)
by at most \(JK\), deterministically. Indeed every full block
has exactly \(qK\) predicted hits.

For a fixed reference let \(b'\) be the number of colors whose
single marks from \eqref{eq:winner} are unbalanced at a given
strict parameter. The other colors agree with the predictions.
We claim that for \(b'\le B\), all changes from the predictions
are confined to a fixed set of \(O(B)\) colors. Colors that can
never be balanced contribute at most \(B\) such colors, or no
parameter qualifies. For all other colors, and for each ordered
pair \((i,j)\), list the points predicted in row \(i\)
with \(j\in I_x\), in increasing order of \(a_{xi}-a_{xj}\).
A successful challenge by \(j\) occurs exactly when
\(u_j-u_i>a_{xi}-a_{xj}\). It forces the point to leave
its predicted row, even if a third row wins. By uniqueness
the color must be unbalanced. All these prefixes have length
at most \(rB\), proving the claim. On this set all pairwise
comparisons have at most \(C(B+1)^A\) joint outcomes, since
each difference of parameters passes through \(O(B)\)
thresholds. In particular the number of possible changes
at fixed \(b'\) is polynomial in \(b'+1\), independently of
\(N\).

Let \(X\) be the single-mark hit count minus its prediction.
For each change pattern, Lemma~\ref{lem:tight} gives
\(\E X\ge b'/K\). A block with \(b_j\) changed colors
contributes a random variable in \([-b_j,b_j]\), and
\(\sum_j b_j^2\le Kb'\). Hoeffding's inequality \cite{Hoeffding} gives
\[
                 \Prb(X<0)\le\exp(-b'/(2K^3))\quad(b'>0).
\]
The sum over all references and all patterns with \(b'>B_0\)
is below \(1/4\) for a constant \(B_0\). For \(b'\le B_0\)
one always has \(X\ge-B_0\). Actual retained hits include
all the single-mark hits.

Finally, queries without a reference have mean at least
\(qN+N/(2K)\). The same inequality on blocks bounds the
probability of fewer than \(qN\) hits by
\(\exp(-N/(2K^3))\) for each such query. There are only
polynomially many queries. For large \(N\) the total failure
probability is below one, proving \(D\ge qN-O(1)\).
A larger constant handles small \(N\).

\subsection{The line}
For \(d=1\) only \(r=2m+1\) remains. Failure of an intersection
of nonempty intervals means that one lies strictly to the
left of another. It therefore suffices to consider two
ordered part labels \(i,j\) and a cut avoiding the sample.
Mark points to the left with \(i\) and to the right with \(j\).
A failed partition after deletions has deleted every hit of
one such test, also when nothing remains.

Order the points in a color as \(x_1\le\cdots\le x_r\).
If the cut has \(a\) points to its left, the hit probability is
\(1-a(r-a)/(r(r-1))\), minimized at \(a=m,m+1\).
Predict the first \(m\) points in row \(i\), the last \(m\)
in row \(j\) and give \(x_{m+1}\) its actual mark.
Order colors by these medians and use the same random blocks
as before. At most one full block straddles a median threshold.
The predicted count differs from \(qN\) by at most \(2K\).

If \(b'\) colors are unbalanced, they lie among the first
\(b'\) colors in increasing order of \(x_{m+2}\) or the first
\(b'\) in decreasing order of \(x_m\). Ties enter as a group.
On these at most \(2b'\) colors the cut produces at most
\(2rb'+1\) different change patterns for a fixed pair of part
labels. The same summable probability bound proves the
bounded loss on the line.

\section{One choice per color}\label{sec:round}
We next reduce simultaneous rounding of all queries to a
signing problem. For one color \(c\), a permutation \(\pi\)
and a query \(\alpha\), write \(H_{\alpha c}(\pi)\in\{0,1\}\)
for the hit indicator. The slack count of query \(\alpha\)
is \(b_\alpha\).

\begin{lem}\label{lem:round}
Suppose that for each color we may give any disjoint pairs
of its \(K\) permutations. Index all pairs by \(j\), and write
\(c(j)\) for the color of pair \(j\). Form the matrix
\begin{equation}\label{eq:matrix}
 D_{\alpha j}=H_{\alpha,c(j)}(\pi_j^+)
                        -H_{\alpha,c(j)}(\pi_j^-).
\end{equation}
Suppose every such matrix has signs \(\chi_j\in\{-1,1\}\)
with \(|\sum_j D_{\alpha j}\chi_j|\le R_\alpha\)
simultaneously for all rows, where \(R_\alpha\) is independent
of the pairs. There is a colorful partition hitting at least
\[
                 qN+b_\alpha/K-1-R_\alpha
\]
colors in every query \(\alpha\).
\end{lem}
\begin{proof}
Start from uniform probabilities and round to multiples of
\(2^{-l}\), \(2^l\ge KN\), with numerators rounded up or
down to keep each color's total probability one. The initial
change in each expected count is at most \(NK2^{-l}\le1\).
At denominator \(2^j\), \(j\ge1\), pair the odd numerators
within each color. Their number is even. In a pair add the
chosen sign to the first numerator and subtract it from the
second. This preserves nonnegativity and the total and makes
all numerators even. The change in row \(\alpha\) is at most
\(2^{-j}R_\alpha\) in modulus. Halve the numerators and the
denominator and repeat with new pairs. Since
\(\sum_{j=1}^l2^{-j}<1\), at denominator one we have the
claimed partition.
\end{proof}

In particular,
\begin{equation}\label{eq:slack}
       b/K-C\sqrt{bL}\ \ge\ -C^2KL/4 .
\end{equation}
Thus a signing error \(O(L^\beta+\sqrt{b_\alpha L})\)
for \(\beta\ge1\) gives loss \(O(L^\beta)\).
All signings below use one sign per column of \eqref{eq:matrix},
even if its contributions occur in several orders or lists.

\subsection{A common order and one fewer threshold}
A threshold record in a column consists of a type, a bounded
real coefficient and at most \(u\) real coordinates. A query
reads a record when its type is requested and all its
coordinates pass the indicated thresholds. Inequalities may
point either way, with strict or weak endpoints. In the next
lemma a read can also require the column to lie in a specified
prefix of one fixed common order of the columns.
The number of types, records per column and reads per query
are bounded by constants independent of \(N\). A read of a
type sums the coefficients of its qualifying records.

\begin{lem}\label{lem:prefix}
Suppose there are \(N^{O(1)}\) queries and the columns have
such a common order and records with at most \(u\) coordinates. For each query, let \(P_\alpha\)
be the coefficient vector defined by a bounded number of
these reads. Suppose \(E_\alpha=D_\alpha-P_\alpha\) has
bounded entries supported on \(O(b_\alpha)\) columns. Then
one signing gives
\[
          |D_\alpha\chi|\le
            C\big(L^{u+1/2}+\sqrt{b_\alpha L}\big)
                 \quad\text{for all }\alpha .
\]
\end{lem}
\begin{proof}
Let \(n\le KN/2\) be the number of columns. The case \(n=0\)
is immediate. We use the following signed partial sum theorem
of Banaszczyk \cite{Ban} in the form of
\cite[Lemma~9]{Nik}. For vectors \(v_j\) of Euclidean norm
at most one and a centrally symmetric convex body \(\mathcal B\)
of standard Gaussian measure at least \(1-1/(2n)\), there
are signs for which every partial sum
\(\sum_{j\le l}\chi_j v_j\) lies in \(5\mathcal B\).

Within each type sort the record positions in every coordinate,
breaking ties consistently. Pad the lists to powers of two.
Assign an orthogonal coordinate to every product of dyadic
tree intervals, keeping types separate. A record contributes
its coefficient to each product containing it, hence to
\(O(L^u)\) coordinates. Sum the resulting vectors in a column.
Since a column has boundedly many records, its norm is
\(O(L^{u/2})\). A query range decomposes into a disjoint union
of \(O(L^u)\) such products by the binary prefix or suffix
decomposition in each coordinate. A tied group always enters
or leaves together. The indicator vector of these products
has norm \(O(L^{u/2})\), and its scalar product with the
column vector gives the desired coefficient before imposing
the prefix. Use a single coordinate for a type with no tests.

Divide column vectors by \(C L^{u/2}\) and multiply reading
vectors by the same factor. The former now have norm at most
one and the latter have norm \(O(L^u)\). Append a private
unit coordinate to each column. On these coordinates
\(E_\alpha\) is a reading vector of norm \(O(\sqrt{b_\alpha})\)
using the full sequence. Divide the extended columns by
\(\sqrt2\) and multiply all reading vectors by \(\sqrt2\).

For every nonzero reading vector \(w\) impose the slab
\[
                   |\ip{w}{x}|\le C_0\sqrt L\,\norm w_2 .
\]
There are only polynomially many such vectors. By Gaussian
tails and a union bound, the intersection has measure at least
\(1-1/(4n)\) for suitable \(C_0\). Intersect with a centered
ball of sufficiently large radius to lose at most \(1/(4n)\)
more. Apply the signed partial sum theorem. Each query needs
only a bounded number of scalar products, taken at their
respective prefix lengths, including the full sequence for
the error. This proves the estimate.
\end{proof}

\section{One extra point per color}\label{sec:one}
Let \(r=mh+1\), \(d\ge2\), \((d,r)\ne(2,4)\).
For each tight color the unique row of size \(m+1\) is called
the heavy row. We prove the sharp upper bound on \(G\)
in Theorem~\ref{thm:loss}. The initial references are the
ones chosen in Section~\ref{sec:bounded}.

\subsection{The role of a point that can win every row}
For a fixed reference and color, consider queries assigned
that reference on which the color is tight. Let \(J_x\)
consist of the rows won by point \(x\) in these queries.
For a fixed permutation the hit depends only on the heavy row
by Lemma~\ref{lem:winner}. If its value for heavy row \(i\)
is \(b_i\), with arbitrary zero values for missing cases,
the hit equals
\begin{equation}\label{eq:heavy}
             \sum_{i=1}^h b_i\left(
               \sum_x\one\{i(x)=i\}-m\right).
\end{equation}
If every \(J_x\) has size at most \(h-1\), one can determine
the winner of \(x\) by comparing only the rows in \(J_x\).
Thus \eqref{eq:heavy} is a bounded sum of products of at most
\(h-2=d-1\) threshold indicators in the differences \(u_j-u_i\).
With no tight query at a reference use zero there.

Call a color \emph{mobile} if some point \(p\) has
\(J_p=[h]\) for at least one initial reference. Fix one
such point and reference per mobile color.

\begin{lem}\label{lem:blocks}
For a mobile color, the \(mh\) points other than \(p\)
fall into \(h\) fixed groups of size \(m\). Every query on which
this color is tight sends each group intact to a different row.
The row containing \(p\) is heavy.
\end{lem}
\begin{proof}
Choose a witness parameter \(u^{(i)}\) for each win of \(p\)
in row \(i\). Normalize it by an additive constant so that
\(\max_j(a_{pj}+u^{(i)}_j)=0\). The point \(p\) is eligible
in all rows. At \(v_j=\max_i u_j^{(i)}\) it ties in every
row. Count all tied winners. For any row \(j\), a point
winning there at \(v\) also wins at a strict parameter supplying
the maximum for coordinate \(j\), since all competing scores
can only decrease when returning to that parameter.
Thus every row has at most \(m+1\) winners at \(v\).
The point \(p\) alone uses all \(h-1\) extra incidences
available beyond one per point. Every other point therefore
has a strict winner and each row has \(m\) such points.
They give the groups \(S_i\).

Raising coordinate \(i\) slightly at \(v\) gives a strict
assignment with heavy row \(i\), with the groups unchanged.
Uniqueness for a prescribed row count identifies these
assignments with the original witnesses. Each witness has some
heavy row, and in the constructed assignment with that heavy
row \(p\) wins precisely there.

Now take any other query on which this color is tight.
Connect group \(S_i\) to a new row if it has a point there.
For \(m\ge2\), any \(l\) groups have \(lm\) points while
\(l-1\) new rows contain at most \((l-1)m+1<lm\).
Hall's theorem gives a perfect matching. For \(m=1\) the
fixed points form a reference shared by the \(h\) old
witnesses. Applying Lemma~\ref{lem:winner} with that reference
shows that \(p\) has all barycentric coordinates positive,
since it wins every row. Each new row must be positive at
some fixed point because negativity at all of them would force
negativity at \(p\) by affinity. The \(h\) fixed points thus
occupy distinct rows.

Relabel the new rows according to the matching. One matched
point from each \(S_i\) forms a common reference for all
witnesses and the new query. With this reference the witnesses
already realize every heavy row. Uniqueness for the heavy row
of the new query proves the assertion.
\end{proof}

\subsection{A simultaneous reference}
Let \(M_0\) be the number of mobile colors. If \(M_0>0\)
call a query \emph{near} when \(b_\alpha\le M_0/(2(h+1))\).
Any \(h+1\) or fewer near queries share a mobile color tight
on all of them. If \(M_0=0\) no special reference is needed.

\begin{lem}\label{lem:align}
The near queries can be indexed consistently by the same
\(h\) local rows and have a common reference simplex.
Every mobile color tight in two such queries has its fixed
groups in the same local rows in both.
\end{lem}
\begin{proof}
For two near queries, align their rows by the fixed groups
of a shared tight mobile color. Taking one point from each
group gives a shared reference. For two parameter vectors
\(u,u'\) read in this reference, any point of a color tight
in both queries that moves from \(i\) to \(j\ne i\) satisfies
\[
                      u'_j-u_j>u'_i-u_i
\]
by the two strict comparisons. Thus the directed graph of
such moves is acyclic. If a second shared tight mobile color
aligned the rows differently, its nonempty fixed groups
would give a nonidentity permutation of the rows, hence a
directed cycle. The alignment is independent of the shared
color. A color shared by three near queries proves transitivity.
Fix any one near query as the basis for the labels.

For each row \(i\) and each near query take the open convex
set where \(F_i>0\) and all the other retained functions
are negative. Any \(h=d+1\) or fewer of these sets for a
given row intersect by a shared tight mobile color.
The finite Helly theorem gives a common point \(A_i\)
for each row. These points are the required reference.
The assertion is vacuous if there are no near queries.
\end{proof}

\subsection{A common order for the full-dimensional comparisons}
On near queries use the common reference for the mobile
colors. For each such color tight on at least one near query,
the fixed groups have the same row labels wherever it is tight.
Its hit for any permutation is a function of the winning row
of \(p\) and the injection of the local rows into part labels.
Tabulate these finitely many possibilities.
Write \(c_i=\log\lambda_i(p)\) on positive coordinates.
Replace missing coordinates by finite numbers sufficiently
negative never to win in the relevant finite set of queries.
A small perturbation may be used to avoid any pairwise ties
without changing the required strict winners. The winning
row maximizes \(z_i=c_i+u_i\).

Take a fixed vector \(a\) with all coordinates nonzero and
\(\sum a_i=0\). Order these colors by decreasing \(a\cdot c\),
keeping each color's columns together. Append the remaining
columns in any order. For a target row \(i\) put
\[
      Y_j=z_i-z_j,\qquad X_j=-a_jY_j\quad(j\ne i),
             \qquad T=\sum_{j\ne i} X_j=a\cdot z .
\]
Expand \(\prod_{j\ne i}\one\{Y_j>0\}\) by writing each factor
as \(\one\{X_j>0\}\) or its complement. Only one term has
all \(d\) comparisons. With \(J=[h]\setminus\{i\}\),
\begin{equation}\label{eq:cut}
 \prod_{j\in J}\one\{X_j>0\}
    =\one\{T>0\}
        \sum_{S\subsetneq J}(-1)^{|S|}
               \prod_{j\in S}\one\{X_j\le0\}.
\end{equation}
Indeed when \(T>0\) at least one \(X_j\) is positive,
and when \(T\le0\) not all are positive. The outside factor
selects the single common prefix \(a\cdot c>-a\cdot u\).
Every remaining product uses at most \(d-1\) thresholds.
The prefix is independent of the target row \(i\).

Apply these formulas to the two choices in a column of
\eqref{eq:matrix}. For nonmobile colors use \eqref{eq:heavy}
with the initial reference. The records have boundedly many
types, consisting of reference, row labels, target row and
ordered comparisons. There are boundedly many records per
column, and each query makes boundedly many reads, using the
full sequence where no prefix is needed.
On queries that are not near use zero for mobile colors,
which then number \(O(b_\alpha)\). A mobile color never
tight on a near query also needs only zero there. On queries
lacking an initial reference \(N<2b_\alpha\), so all columns
may use zero. In every case the error has bounded entries
on \(O(b_\alpha)\) columns, since each slack color accounts
for at most \(K/2\) columns. Lemmas~\ref{lem:prefix}
and \ref{lem:round} with \(u=d-1\), followed by
\eqref{eq:slack}, prove
\begin{equation}\label{eq:one}
                 D(N,r,d)\ge qN-O_{r,d}(L^{d-1/2}).
\end{equation}

\section{A comparison bound from vacant places}\label{sec:capacity}
We now allow all \(1\le k<h\). The geometric lemma below
applies whenever we have a reference and each winning row
contains at most \(m+1\) points of the given color.
It allows empty rows, which will be useful in the plane.

\begin{lem}\label{lem:capacity}
Fix the data \(a_{xi}\), \(I_x\) for the \(r\) points of one
color in \eqref{eq:winner}. On a finite set of strict parameters
for which each row wins at most \(m+1\) points, the indicator
of any given winning assignment is a signed sum of boundedly
many products of at most \(s\) tests of the form
\[
                        u_j-u_i>c .
\]
The number of products and the bound on the absolute value
of their sum even away from the given parameters depend only
on \(r,h\).
\end{lem}

\begin{proof}
Ignore an empty set of parameters or an assignment never
realized, using zero. Normalize the parameters
\(u^1,\ldots,u^l\) to have maximum coordinate zero, and put
\begin{equation}\label{eq:hull}
 \kk=\big\{\max_{\nu}(u^\nu+t_\nu\one):
                    \max_\nu t_\nu=0\big\},
\end{equation}
with the maximum taken coordinate by coordinate. Choose
\(R>\max_{\nu,i}|u_i^\nu|\). One may truncate \(t_\nu\)
from below at \(-R\) without affecting the maximum. This
makes \(\kk\) a compact finite union of polytopes, by
partitioning the parameter domain according to which terms
give the maxima.

For \(v\in\kk\) let \(T_x(v)\) consist of all rows attaining
the maximum at \(x\). If \(v_i=u_i^\nu+t_\nu\) and
\(i\in T_x(v)\), then for each \(j\in I_x\)
\[
   a_{xi}+u_i^\nu+t_\nu\ge a_{xj}+v_j
                           \ge a_{xj}+u_j^\nu+t_\nu.
\]
Thus every point counted for row \(i\), ties included, wins
that row at the same strict parameter \(u^\nu\).
Summing the row capacities gives
\begin{equation}\label{eq:ties}
                     \sum_x(|T_x(v)|-1)\le h(m+1)-r=s .
\end{equation}

Fix a realized assignment \(A\). Write \(E_A\) for its
indexed inequalities
\[
           v_j-v_i\le c_e=a_{xi}-a_{xj},
   \qquad e=(x,i,j),\quad i=A(x),\quad j\in I_x\setminus\{i\}.
\]
Let \(P\) be the set in \(\kk\) satisfying all of them, and
let \(H_e\) be its subset with equality at \(e\). Put
\(P_J=\bigcap_{e\in J}H_e\) for nonempty \(J\subseteq E_A\)
and \(P_\varnothing=P\). If \(P_J\ne\varnothing\), then
\(|J|\le s\) by \eqref{eq:ties}. Keeping point labels in this
count allows different points to define the same hyperplane.

Each nonempty \(P_J\) is contractible. For \(v,w\in P_J\)
use the path
\[
       \Gamma(v,w,t)=\max(v,w+t\one)-\max(0,t)\one,
                     \qquad -2R\le t\le2R .
\]
It stays in \(\kk\) by taking maxima of the coefficients in
\eqref{eq:hull}. Each difference inequality shared by \(v,w\)
is preserved under this operation, and equality is a pair
of opposite inequalities. Fixing \(w\) contracts \(P_J\)
to \(w\).

Now take one of the strict parameters \(u\notin P\) and let
\(B\) be the set of violations. We need the Euler characteristic
of \(U=\bigcup_{e\in B}H_e\). Starting at any \(v\in P\),
the path \(\Gamma(v,u,t)\) still satisfies the inequalities
outside \(B\). For \(e\in B\), \(u_j>u_i+c_e\), so along
the path the inequality at \(e\) holds exactly when
\(t\le v_i+c_e-u_j\). The last admissible time is therefore
\[
                    t_*(v)=\min_{e\in B}(v_i+c_e-u_j).
\]
It is continuous and lies between \(-2R\) and \(2R\).
Indeed, for a violated inequality, \(v_j\le v_i+c_e\) and
\(u_j>u_i+c_e\). Stopping there sends \(P\) into \(U\).
Interpolating the time from \(-2R\) to \(t_*(v)\) gives a
homotopy in \(P\). If \(v\in H_e\) for some \(e\in B\),
then for all these times \(u_j+t\le v_j\) and \(u_i+t<v_i\).
That equality is preserved, so this homotopy also restricts
to \(U\). Hence \(U\) is homotopy equivalent to \(P\) and
has Euler characteristic one.

All the sets involved are compact finite unions of polytopes.
By ordinary inclusion and exclusion for Euler characteristic
on a common subdivision, on every given strict parameter \(u\)
we have
\begin{equation}\label{eq:euler}
 \one\{\text{assignment }A\}
   =\sum_{\substack{J\subseteq E_A\\ P_J\ne\varnothing}}
        (-1)^{|J|}\prod_{e\in J}\one\{u_j-u_i>c_e\}.
\end{equation}
For \(u\in P\) the empty term alone contributes.
Otherwise the sum equals \(1-\chi(U)=0\).
The number of terms is at most \(2^{r(h-1)}\).
\end{proof}

For a fixed permutation add \eqref{eq:euler} over the at
most \(h^r\) assignments yielding a hit. Do this for each
color and reference using the queries where that color is
tight. For queries with no reference use zero. Outside the
planar exception the entries of \eqref{eq:matrix} thus have
the representation
\begin{equation}\label{eq:PE}
 D_\alpha=P_\alpha+E_\alpha,\qquad
 \norm{E_\alpha}_\infty=O(1),\qquad
 |\operatorname{supp}E_\alpha|=O(b_\alpha).
\end{equation}
Indeed \(P_\alpha\) is exact on tight colors whenever the
reference exists, and otherwise \(N<2b_\alpha\). Each
column contributes a bounded number of threshold records
of dimension at most \(s\). There are boundedly many types
because the reference list, part labels and comparison index
patterns all have bounded size.

\subsection{Turning records into lists}\label{sec:lists}
On any set of \(n\) active columns, give a record with \(l\ge1\)
comparisons its \(l\) threshold values as coordinates.
Sort and use dyadic tree intervals in the first \(l-1\)
coordinates. For each product of these intervals, form a
list of its records sorted by the last coordinate, with its
orientation chosen so a read takes a prefix. A record without
comparisons uses a single full-list read. As in
Lemma~\ref{lem:prefix}, the selected dyadic products form
a disjoint decomposition of the desired range.
Writing \(U=L^{s-1}\), we get three properties.
\begin{enumerate}
\item The total length of the lists is \(O(nU)\).
\item A query reads \(O(U)\) prefixes.
\item In those prefixes each column occurs only \(O(1)\)
times, counting absolute multiplicities, even if we keep
only a subinterval of each prefix.
\end{enumerate}
The last assertion uses disjointness for each original
record, despite its presence in many different lists.
These properties hold anew upon restriction to any set
of columns.

\section{Signing several lists at once}\label{sec:sign}
We give the signing estimate used for the remaining ranges of
parameters. The proof combines exact linear constraints with
an estimate for the energy in the sparse rows. Our covariance
argument follows the method of \cite{Bansal}.

\begin{lem}\label{lem:cov}
If \(V\subset\R^p\) has codimension at most \(p/8\), there
exists a real symmetric matrix \(Q\) such that
\[
  0\preceq Q\preceq I,\qquad \operatorname{im}Q\subset V,\qquad
  \tr Q\ge p/2,\qquad Q\preceq4\diag Q ,
\]
where \(\diag Q\) retains only the diagonal.
\end{lem}
\begin{proof}
Impose the first two conditions on \(Q\).
For any \(Y\succeq0\) put \(D_0=\diag Y\). Coordinates with
zero diagonal have zero rows and columns in \(Y\). On the
remaining coordinates the matrix \(D_0^{-1/2}YD_0^{-1/2}\)
has trace at most \(p\). Its subspace for eigenvalues at
most four, transformed back by \(D_0^{-1/2}\) and augmented
by the zero coordinates, has dimension at least \(3p/4\).
On this subspace \(Y\) as a quadratic form is bounded by
\(4D_0\). Take \(Q\) to be the orthogonal projection onto
the intersection with \(V\). Then
\[
          \tr Q+\tr\big((4\diag Q-Q)Y\big)\ge5p/8.
\]
Indeed, the second term is \(\tr(Q(4D_0-Y))\ge0\).
Restrict \(Y\) to \(\tr Y\le T\) and apply the finite-dimensional
minimax theorem to this biaffine functional on compact convex
sets. One \(Q_T\) works for all such \(Y\). A convergent
subsequence as \(T\to\infty\) gives one \(Q\) working for
every \(Y\succeq0\). First set \(Y=0\), then take arbitrarily
large positive multiples of rank-one tests.
\end{proof}

\begin{lem}\label{lem:sign}
Suppose a matrix \(D\) with bounded entries, \(n_0=O(N)\)
columns and polynomially many rows admits on every active
set of \(n\) columns a description by lists and errors.
The list lengths total \(O(nA)\), each row uses \(O(B)\)
prefixes, and each column occurs a bounded number of times
among the selected records for that row. Coefficients of
records are bounded. Assume \(A,B\ge1\) and each error
row has bounded entries on \(O(b_\alpha)\) columns.
Then one signing gives
\begin{equation}\label{eq:changing}
          |D_\alpha\chi|
          \le C L\big(\sqrt{AB}+\sqrt{b_\alpha}\big)
                       \quad\text{for every row}.
\end{equation}
If the error on every active set is the restriction of a
fixed row \(E_\alpha\), one can instead obtain
\begin{equation}\label{eq:fixed}
         |D_\alpha\chi|\le C\big(L\sqrt{AB}
                                  +\sqrt{b_\alpha L}\big).
\end{equation}
\end{lem}

\begin{proof}
Take \(n_0>0\). Start with \(x=0\) in the cube
\([-1,1]^{n_0}\), use step parameter
\(\epsilon=1/(100(n_0+1)^3)\), and freeze a coordinate once
\(|x_i|\ge1-\epsilon\sqrt{n_0}\).
At the start of a stage on \(n\) unfrozen columns, choose
their lists and cut each list into consecutive blocks of
length \(M=\lceil C_0 A\rceil\) with a possible shorter
last block. Require the increment of each full block sum
to be zero. Taking \(C_0\) large makes the number of linear
constraints at most \(n/16\). Keep these blocks throughout
the stage.

While the current number \(p\) of unfrozen columns exceeds
\(n/2\), apply Lemma~\ref{lem:cov} to the common nullspace
of the block constraints restricted to them. With a fresh
vector \(\xi\) of independent uniform signs, take the step
\[
                y=\epsilon Q^{1/2}\xi,\qquad x\gets x+y,
\]
extending \(y\) by zeros. All choices preceding \(\xi\) depend
only on the past. Steps preserve the constraints and stay in
the cube since \(\norm y_2\le\epsilon\sqrt{n_0}\).
Their conditional mean is zero and conditional covariance is
\(\epsilon^2Q\) on the active coordinates.

End a stage upon reaching at most \(n/2\) active columns
or after \(T=\lceil32/\epsilon^2\rceil\) steps. Pad it by
zero steps if necessary. Every actual move increases
\(\norm x_2^2\) in conditional expectation by at least
\(\epsilon^2 n/4\). The total increase over a stage is at
most \(n\), so the conditional expected number of moves is
at most \(4/\epsilon^2\). Failure to halve the active set
has conditional probability at most \(1/8\).
Use \(J=4\lceil\log_2(2n_0+2)\rceil\) stages, with empty
stages counted as successes. By Markov's inequality, with
probability at least \(3/4\) fewer than half the stages fail,
which suffices to freeze everything.

\smallskip
\noindent\emph{List contributions.}
Fix a row. In each selected prefix the full blocks have
zero increment. The remaining tails have \(O(AB)\) records
in total and each column has bounded multiplicity in them.
Combine them by column into a vector \(z\) determined at
the start of the stage, with \(\norm z_2^2=O(AB)\).
For \eqref{eq:changing} add the stage's error row to \(z\),
so that now \(\norm z_2^2=O(AB+b_\alpha)\).
The increment of the true row is then \(z\cdot y\).
In the fixed case we first bound only the increment of
\(D_\alpha-E_\alpha\). For the past \(\F\), the sign moment
bound \(\cosh v\le\exp(v^2/2)\) gives
\[
 \E\big[\exp(t z\cdot y)\mid\F\big]
    \le\exp(t^2\epsilon^2 z^{\mathsf T}Qz/2)
    \le\exp(t^2\epsilon^2\norm z_2^2/2),
\]
with vectors restricted to unfrozen coordinates.
Iterating over the \(JT\) steps costs \(JT\epsilon^2=O(L)\).
An exponential tail estimate and a union bound over the
polynomially many rows give \eqref{eq:changing} for \(x\)
with failure probability below \(1/8\), or the bound
\(O(L\sqrt{AB})\) for all the fixed list contributions.
The list representation may change between stages because
we sum the increments of one fixed row of the matrix.

\smallskip
\noindent\emph{Fixed sparse contributions.}
Scale one fixed error row to a vector \(a\) with \(|a_i|\le1\)
and support size \(b'=O(b_\alpha)\). For
\(|\lambda|\le1/512\) put \(\theta=64\lambda^2\).
Consider, over all stages at once,
\[
   Z(x)=\exp\left(\lambda a\cdot x+
                   \theta\sum_i a_i^2(1-x_i^2)\right).
\]
The exponent changes by \(z=g\cdot y-\theta W\), where
\(g_i=\lambda a_i-2\theta a_i^2x_i\) and
\(W=\sum_i a_i^2 y_i^2\). Put \(V=\E(W\mid\F)\).
We have \(\E(z\mid\F)=-\theta V\) and
\[
 \E((g\cdot y)^2\mid\F)
 \le4\epsilon^2\sum_i Q_{ii}g_i^2
 \le(25/4)\lambda^2V ,
\]
since \(|g_i|\le5|\lambda a_i|/4\).
Also \(0\le W\le\epsilon^2 n_0\le1\), so
\[
       \E(z^2\mid\F)\le(25\lambda^2/2+2\theta^2)V
                         \le\theta V .
\]
The step size gives \(|z|\le1\). Hence
\(\exp z\le1+z+z^2\) makes \(Z\) a supermartingale.
Its initial value is at most \(\exp(64\lambda^2 b')\)
and the terminal energy term is nonnegative.
For \(b'>0\), choosing
\(|\lambda|=\min(t/(128b'),1/512)\) with either sign gives
\[
       \Prb\{|a\cdot x|\ge t\}\le
              2\exp\big(-c\min(t^2/b',t)\big).
\]
The zero vector requires no estimate.
With \(t=C_1(\sqrt{b'L}+L)\), a union bound costs less
than \(1/8\) in probability. Finally intersect with the
freezing and list events and round each coordinate to the
nearer sign. Every true row has bounded entries, so the
rounding adds \(O(n_0^{3/2}\epsilon)=O(1)\). Since
\(\sqrt{AB}\ge1\), this proves both estimates.
\end{proof}

In \eqref{eq:PE} the error row is fixed at the start of a
signing. Use the list construction of Section~\ref{sec:lists}
with \(A=B=L^{s-1}\). Equations \eqref{eq:fixed}
and \eqref{eq:slack}, together with Lemma~\ref{lem:round},
give \(G=O(L^s)\) outside the planar exception.
For \(s=1\) the fixed-error estimate prevents the sparse
part from costing a second logarithm.

\begin{cor}\label{cor:lineall}
For \(d=1\) one has \(D_{\rm eq}(N,r,1)\ge\theta N-O_r(L)\).
\end{cor}
\begin{proof}
Apply the dyadic rounding proof of Lemma~\ref{lem:round} to
the distributions at the end of Section~\ref{sec:game},
with \(r^r\) possible maps per color. Track also the sizes
of the parts. Take \(2^l\ge Nr^{r+1}\) at the initial rounding
step. Each map contributes at most \(r\) to a part size, so
the initial error in each row is at most one.
For each pair of labels, a cut reads an
indicator for each map which is a function of the number
\(a\) of points to the left. Write it as its initial value
plus the first differences at the \(r\) successive ordered
points. A cut therefore reads a bounded number of prefixes
of lists ordered by these points. Ties enter together.
A single-label check and a part size use full lists.
For any disjoint pairing of maps within colors, take the
corresponding differences of the records. The number of
lists is bounded, their total length on \(n\) active columns
is \(O_r(n)\), and each column has bounded multiplicity.
Lemma~\ref{lem:sign} with \(A=B=1\) and no errors gives
signing cost \(O_r(L)\). Dyadic rounding, followed by
moving \(O_r(L)\) points to obtain equal part sizes, proves
the bound for all cuts and label checks. These suffice by
the interval criterion in Section~\ref{sec:bounded}.
\end{proof}

\section{Four points of each color in the plane}\label{sec:four}
Now \(r=4,\ h=3,\ q=2/3\).
The two tight row patterns \(2,1,1\) and \(2,2,0\)
can coexist. A test with many tight colors may consequently
lack a three-point reference among them. We first prove a
planar covering fact.

\begin{lem}\label{lem:shallow}
For \(P\) indexed planar points and \(1\le t\le P\), there are
\(O(P/t)\) groups of at most \(3t\) points each such that
every halfplane trace of size at most \(t\) lies in some group.
\end{lem}
\begin{proof}
Strict traces suffice, by moving a boundary slightly outward
for closed traces. Choose a witness for each of the finitely
many strict traces. Perturb the points to general position,
preserving those signs, with different first coordinates and
different slopes for distinct point pairs. A cover for the
perturbation works for the old traces by index. Vertical
boundaries can be rotated slightly.
It suffices to cover upper traces \(y>ax+b\) and then repeat
for lower traces. Under \(p_j=(x_j,y_j)\mapsto l_j(a)=y_j-ax_j\)
an upper trace is a prefix in decreasing order of line height
at a generic \(a\).

If \(2t\ge P\), take one group. Otherwise count crossings
with at most \(2t\) lines strictly above them. Keeping each
line independently with probability \(1/(2t)\) puts each
such crossing on the upper envelope of the sample with
probability at least
\[
                 (2t)^{-2}(1-1/(2t))^{2t}\ge1/(16t^2).
\]
The number of envelope changes is at most the sample size,
since each line is highest on an interval. Taking expectations
bounds the number of counted crossings by \(8Pt\).
A change in the set of the first \(j\) indices occurs at a
crossing with precisely \(j-1\) lines above it. For some
\(t\le j\le2t\), the set therefore changes at most \(8P\)
times. Divide the sweep into pieces of at most \(t\) changes
each. The union of the top \(j\) on one piece contains at
most \(j+t\le3t\) indices and covers every required prefix
there. This gives the stated number of groups.
\end{proof}

\subsection{A pair of rows and a local third point}
Work on any set of \(n>0\) active columns. Let \(S\) be its
colors, so \(n/12\le|S|\le n\). Keep the global slack count
\(b=b_\alpha\) for a query. If fewer than half of \(S\) are
tight, set its approximation to zero. Then \(n\le24b\).
Otherwise the sampling argument of Section~\ref{sec:bounded}
gives a choice from a bounded list of tight colors. Pick two
points \(A,B\) of such a color with different exclusive rows,
locally 1 and 2. If present label the third row 3.

For a baseline assignment give the two largest values of
\(F_1\) in each color to row 1 and the others to row 2, breaking
ties by point index. This is exact on a tight color with no
point positive in row 3. Indeed, it then has counts \(2,2,0\)
in this order. The linear part of \(F_1\) is nonzero by its
opposite signs at \(A,B\). Its direction alone determines the
order within the color. For each point pair this order changes
at most twice on the circle unless the points coincide.
Hence each baseline hit is a sum of a bounded number of arc
indicators, including singleton arcs at ties. Cut the circle
at a fixed direction and use differences of strict and weak
prefixes to include or exclude each endpoint.

For a third row put \(H=\{x:F_3(x)>0\}\) on the \(P=4|S|\)
indexed points, and write \(a=|H|\). When \(a\le8b\) the
baseline needs correction on at most \(9b\) colors, which
we leave in the error. With no third row the same conclusion
holds. Otherwise \(a>8b\). Choose the smallest dyadic
\(t\ge a\), capped at \(P\). Then \(a\le t<2a\).
Lemma~\ref{lem:shallow} provides a group \(G_0\) containing
\(H\), of size less than \(6a\). A constant positive
\(F_3\) would contradict the sign at \(A\), so the halfplane
description applies. More than \(a/2\) points of \(G_0\)
are in \(H\) and belong to tight colors, since at most \(4b\)
points come from slack colors.

For each possible group, the sets of such exclusive third
points have polynomial trace growth. On \(l\) indices it
suffices to inspect the signs on at most \(4l\) points of
their colors. Apply the sampling fact at relative size \(1/12\)
within each group. This supplies a point \(C\) from a bounded
list for \(G_0\), exclusively positive in row 3. The three
points \(A,B,C\) form a reference. Use the weighted rule
\eqref{eq:winner} on every color meeting \(G_0\), retaining
the baseline on all other colors. Every tight color is now
predicted correctly, including tight colors meeting \(G_0\)
only outside \(H\).

\subsection{Counting records with a changing reference}
Use the global baseline plus the difference between the
three-row and baseline predictions on the chosen group of
colors. For any fixed reference and group, collect the
parameters where a given color in the group is tight.
Lemma~\ref{lem:capacity} applies with row capacity two, even
for \(2,2,0\). Thus the three-row predictions on these
parameters require at most two thresholds per product.
On other parameters the expressions are uniformly bounded.
Index the correction by colors meeting the group, counting
a color only once within that group.

There are \(O(L)\) size scales, each with total group size
\(O(n)\). Each group has a bounded choice of references and
each color at most twelve columns. Thus the record count
before dyadic decomposition is \(O(nL)\).
Use a dyadic tree on the first coordinate of two-threshold
records, leaving the other for the ordered lists.
The total length becomes \(O(nL^2)\). One query uses only
one group and one reference for its correction, hence just
\(O(L)\) prefixes, with bounded multiplicity per column.
Its residual error has bounded coefficients on \(O(b)\)
columns. This description may be rebuilt for every stage.

Use \eqref{eq:changing} with \(A=L^2,B=L\). The signing
error is \(O(L^{5/2}+L\sqrt b)\). By Lemma~\ref{lem:round}
and \(b/24-C L\sqrt b\ge-6C^2L^2\), the loss is \(O(L^{5/2})\).

\section{Forcing loss with a moving point}\label{sec:lower}
Suppose \(1\le k\le h-2\), so \(s=h-k\ge2\).
We need a discrepancy statement allowing each point to
choose any nonzero ternary vector in fixed dimension.
A lower bound for a single two-coloring problem would leave
this choice untreated.

\begin{lem}\label{lem:ternary}
For fixed \(s\ge2\) and \(J\ge1\) and all sufficiently large
\(N\), there are \(N\) rank vectors \(x_c\in[N]^s\), each
coordinate listing \(1,\ldots,N\) once, with the following
property. For every choice of \(w_c\in\{-1,0,1\}^J\setminus\{0\}\),
some \(t\in\{0,\ldots,N\}^s\) satisfies
\begin{equation}\label{eq:box}
          \left\|\sum_{c:\,x_c\le t}w_c\right\|_\infty
                       \ge c_{s,J}(\log N)^{s-1/2}.
\end{equation}
The order on vectors is coordinatewise.
\end{lem}
\begin{proof}
Use \cite[Proposition~5.2]{Lei}. For any fixed \(\tau>0\)
and all sufficiently large \(M\), there are \(M\) points
of \((0,1)^s\) with no coordinate ties whose anchored-box
incidence matrix \(A\) satisfies, for some \(a>0\),
\[
 \#\{z\in\{-1,0,1\}^M:\norm{Az}_\infty
                    \le a(\log M)^{s-1/2}\}<\exp(\tau M).
\]
This is the existence consequence of the high-probability
statement for independent uniform points. Take \(M=2N\) and
\(\tau=(\log2)/(4J)\). The number of ordered \(J\)-tuples of
these small vectors is less than \(2^{N/2}<\binom{2N}N\).
Each tuple has just one union of supports. Select an \(N\)-set
that is none of these unions. Any assignment in the lemma,
extended by zero outside this set, has exactly that union of
supports across its \(J\) coordinate columns. Some column
therefore exceeds the bound on an anchored box. Replacing
the coordinates of the selected points by their ranks
preserves every such trace.
\end{proof}

\subsection{A second proof of the box estimate}
The following argument gives another way to pass from a
scalar obstruction to simultaneous choices. It uses the
planar theorem of Wei \cite{Wei} and, in higher dimensions,
an intermediate Gaussian estimate of Wengiel \cite{Wengiel}.
The loss in passing to \(J\) coordinates in dimensions at
least three can be taken linear in \(J\).

\begin{lem}\label{lem:mass}
Let \(A\) be a real matrix with \(n\) columns and
\(0<\alpha\le1\). Suppose that for every nonempty subset
\(S\) of the columns there is a vector \(v\in\{-1,0,1\}^n\)
supported in \(S\), with at least \(\alpha |S|\) nonzeros
and \(\norm{Av}_\infty\le D\).
For any centered Gaussian vector \(g\) in \(\R^n\) with
coordinate variances at most one,
\[
       \Prb\{\norm{Ag}_\infty\le 3D/\alpha\}\ge\exp(-C_0 n)
\]
for a universal \(C_0\).
\end{lem}
\begin{proof}
This is a partial-coloring version of the implication in
\cite[Lemma~7.1]{Wengiel}. For integer \(j\ge1\) perform
\(b_j=\lceil j/\alpha\rceil\) rounds on an arbitrary \(S\),
each time removing the support of a vector as in the
hypothesis and stopping if nothing remains. Their sum is
ternary. Its support is contained in \(S\) and misses at most
\(n(1-\alpha)^{b_j}\le n\ee^{-j}\) indices of \(S\).
Its discrepancy is at most \(b_jD\).
Keep one such vector for each different support obtained
as \(S\) ranges over all subsets, including the empty one.
The resulting set \(\mathcal V_j\) has size at least
\[
        2^n\exp\big(-nH(\ee^{-j})\big),\qquad
        H(t)=-t\log t-(1-t)\log(1-t).
\]
Indeed each support accounts for at most
\(\sum_{l\le nt}\binom nl\le\exp(nH(t))\) subsets,
with \(t=\ee^{-j}<1/2\). The binomial bound follows by
weighting the summands by \(t^l(1-t)^{n-l}\).

For any \(b\ge1\), the vectors
\[
           \sum_{j=1}^b2^{-j}v_j,\qquad v_j\in\mathcal V_j,
\]
are distinct for different choices. Multiply by \(2^b\)
and reduce modulo two to read the support of \(v_b\).
This determines \(v_b\) by construction. Subtraction and
division by two recover successive digits in reverse order.
All the sums belong to
\[
          K_0=[-1,1]^n\cap
                \{x:\norm{Ax}_\infty\le 3D/\alpha\}
\]
since \(\sum_{j\ge1}2^{-j}b_j\le 2/\alpha+1\).
On the mesh \(2^{-b}\) they occupy at least
\(2^{bn}\exp(-C_1 n)\) sites, where
\(C_1=\sum_{j\ge1}H(\ee^{-j})<\infty\).
Attach disjoint half-open mesh cubes at these sites and let
\(b\) tend to infinity. The volume of \(K_0\) is at least
\(\exp(-C_1 n)\) by continuity of volume on decreasing
compact neighborhoods.

A maximal packing by translates of \(\frac12 K_0\) with
centers in the unit cube \([-1,1]^n\) has at most
\((6\ee^{C_1})^n\) members by volume. Translates of \(K_0\)
at these centers cover the cube, by symmetry and convexity.
By \v{S}id\'ak's inequality the cube has probability at
least \(\Prb\{|g_0|\le1\}^n\) for \(g_0\) standard normal.
Anderson's inequality bounds the probability of each
translate by that of \(K_0\) itself. We use both inequalities
in the form stated in \cite[Theorems A and B]{Wengiel}, allowing
singular Gaussian vectors. This proves the claim.
\end{proof}

\begin{proof}[Alternative proof of Lemma~\ref{lem:ternary}]
In dimension two apply \cite[Theorem~1.1]{Wei} to each
subset of at least \(N/J\) points in an independent uniform
sample of size \(N\). For each subset, failure of the
two-color lower bound has probability at most \(\ee^{-aN/J}\)
for any chosen \(a>0\), with the lower-bound constant
depending on \(a\). Take \(a>J\log2\) and use a union bound.
For large \(N\), the logarithm of each subset size is at
least \((\log N)/2\). Some coordinate of any proposed
vector assignment has support at least \(N/J\), so this
proves \eqref{eq:box} after taking ranks.

For \(s\ge3\) we detail the external input. By the construction
of \cite[Sections~5--7]{Wengiel}, for each sufficiently large
multiple \(b\) of three there are \(n\le C_s(b+1)^{s-1}2^b\)
points in the unit cube with anchored incidence matrix \(A\)
and a centered Gaussian vector \(g\) of coordinate variances
at most one such that, for any fixed \(C_0>0\) and large
enough \(b\),
\begin{equation}\label{eq:obstruction}
       \Prb\{\norm{Ag}_\infty\le t\}\ge\ee^{-C_0 n}
            \quad\Longrightarrow\quad
             t\ge c_{s,C_0}(b+1)^{s-1/2}.
\end{equation}
Indeed in that paper's notation \(g=Bz\) by Lemma~5.5(c)
and the proof of Proposition~7.2. The number \(n\) is at
most a fixed multiple of \(M\) by (5.4). Use that multiple
times \(C_0\) for \(\kappa\) in Proposition~6.3.
The error \(\rho_b\) tends to zero, while Proposition~5.6(f)
gives the stated power from \(s_*M\). This uses the Gaussian
obstruction before the passage to ordinary two-color
discrepancy.

Take \(b\) the largest multiple of three with
\(C_s(b+1)^{s-1}2^b\le N\), so \(b\asymp_s\log N\).
For \(\alpha=1/J\), Lemma~\ref{lem:mass} and
\eqref{eq:obstruction} imply that some nonempty subset
admits no ternary vector of relative support at least
\(1/J\) and discrepancy at most
\(c_s(\log N)^{s-1/2}/J\), with \(c_s>0\) sufficiently
small. Retain this subset and add points in \((1,2)^s\)
to make \(N\) points. The old boxes avoid all added points.
Among the \(J\) coordinate columns on the retained set,
some one has the requisite support. Passing to ranks,
keeping each tied group consecutive so that the old prefixes
are retained, proves the lemma.
\end{proof}

\subsection{A configuration realizing the box sums}
Index simplex vertices by \(0,\ldots,h-1\), and put
\(J=(r)_h\), the number of injections into the part labels.
Use the ranks from Lemma~\ref{lem:ternary}.
In color \(c\), place \(m\) points at each vertex and one
additional fixed point at vertices \(s+1,\ldots,h-1\).
This accounts for \(mh+k-1=r-1\) points.
Use one further point with barycentric coordinates proportional
to
\begin{equation}\label{eq:config}
   (1,B^{2C_1 x_{c,1}},\ldots,B^{2C_s x_{c,s}},
              0,\ldots,0),\qquad
         C_j=(2N+2)^{j-1},\quad B>h .
\end{equation}
For threshold \(t\), let \(u_i=1\) except for
\(u_j=B^{-C_j(2t_j+1)}\), \(1\le j\le s\).
Use affine functions
\begin{equation}\label{eq:lower-test}
       f_i=u_i\lambda_i-\frac1h\sum_{j=0}^{h-1}u_j\lambda_j .
\end{equation}
They sum to zero. A fixed point has just its own positive row.
For the additional point the nonzero weighted coordinates
have exponents, after a common scaling,
\[
                 0,\qquad C_j(2x_{c,j}-2t_j-1)
                          \quad(1\le j\le s).
\]
The odd factors are nonzero and have absolute value below
\(2N+2\). Thus the maximum occurs at 0 inside the box,
and otherwise at the largest violated coordinate index.
The gap to every other exponent is at least one. Since \(B>h\),
only the maximum exceeds the mean, strictly. There are no
zero signs. The positive counts are always balanced.

Fix any colorful partition. For each injection \(\sigma\)
of the \(h\) rows into the \(r\) parts, delete the colors for
which a positive cell in some row \(i\) is assigned to part
\(\sigma(i)\). Denote the deletion count by \(E_\sigma(t)\).
If a common point remained, all \(f_i\) would be negative at
it, by affinity on the corresponding parts. The unused parts
place no restriction on this argument. Every such deletion
therefore destroys the intersection.

Averaging over injections gives \(qN\) at every threshold.
If the partition depth is \(qN-\Delta\), it follows that
\begin{equation}\label{eq:range}
              qN-\Delta\le E_\sigma(t)\le qN+(J-1)\Delta .
\end{equation}
Change \(t\) to \(t'=(0,t_2,\ldots,t_s)\).
Outside the original box the winning row is unchanged.
Inside, it moves from 0 to 1. Let \(w_c(\sigma)\)
be the hit indicator when the additional point is marked
in row 0 minus the indicator when marked in row 1.
Then
\begin{equation}\label{eq:two}
                 E_\sigma(t)-E_\sigma(t')
                      =\sum_{c:\,x_c\le t}w_c(\sigma).
\end{equation}

Each \(w_c\) is a nonzero ternary vector. Assign \(\sigma(0)\)
to the part of the additional point. Assign the remaining
\(h-1\) rows to distinct other parts, avoiding the parts
of their own fixed points. Each allowed set is nonempty
because \(m+1<r-1\) for the parameters here. Two or more
rows together have all \(r-1\) remaining parts available
since their forbidden sets are disjoint. Hall's theorem
completes the injection. This coordinate of \(w_c\) equals
one. From \eqref{eq:box}--\eqref{eq:two} we obtain
\(J\Delta\ge c_{s,J}(\log N)^{s-1/2}\) for every partition.
All signs used in the finitely many tests are strict.
A simultaneous small perturbation into general position
preserves them.

\begin{cor}\label{cor:finite}
If \(h\) does not divide \(r\), then for every \(N\ge1\)
\[
                       D(N,r,d)\le\lceil qN\rceil-1 .
\]
This assertion requires no asymptotic discrepancy estimate.
\end{cor}
\begin{proof}
Use \eqref{eq:config} for any \(1\le k<h\), now including
\(s=1\), with arbitrary coordinate ranks \(1,\ldots,N\).
The construction and \eqref{eq:two} remain valid. In the
matching argument every remaining row forbids fewer than
\(r-1\) labels. This follows from \(m+1<r-1\) for \(h\ge3\).
For \(h=2\) the only remaining row has \(m<r-1=2m\)
fixed points. If a partition had depth at least \(qN\),
all deletion counts would equal their average \(qN\).
Take \(t=(1,N,\ldots,N)\) in \eqref{eq:two}. Its box
contains exactly one color, forcing that color's nonzero
vector to vanish. General position follows by the same
finite perturbation.
\end{proof}

\begin{ex}\label{ex:tiny}
In the plane take \(r=4,N=3\), with ranks
\((1,2),(2,3),(3,1)\) and \(B=4\). Here \(qN=2\).
The displayed configuration has optimal depth one.
To attain one, put all three moving points in the fourth
part, and distribute the three vertices cyclically among
the first three parts across the colors. Each of the first
three hulls is the full triangle. Conversely, the proof of Corollary~\ref{cor:finite}
bounds the depth by one for this configuration. Fix the first
permutation by relabeling parts. For the other \(24^2\)
choices the minimum of \(E_\sigma(t)\) over the 16 thresholds
and 24 injections equals zero in 528 cases and one in 48
cases. The accompanying program \texttt{boxes.py} enumerates
these tests. The enumeration is a check of the deletion
counts. It is unnecessary for the proof.
\end{ex}

\section{One vacant place and three permutations}\label{sec:star}
Here \(h=d+1\ge4\), \(B=m+1\), and \(r=hB-1\).
One row has \(B-1\) points and is called light. All other
rows have \(B\) points. We prove the matching logarithmic
lower bound on \(G\) without a box discrepancy theorem.

\subsection{Three orders for bounded nonzero integer values}
\begin{lem}\label{lem:perms}
For all large \(N\) there are three orders of \([N]\)
such that, simultaneously for all integers \(M\ge1\), every
assignment of nonzero integers of absolute value at most \(M\)
has a prefix in some order with sum of absolute value
at least \(c\log(N)/M\). Here \(c>0\) is absolute.
\end{lem}
\begin{proof}
The three cyclic orders of Newman and Nikolov
\cite[Section~2]{NN} force large discrepancy for signs.
Allowing both odd and even integers creates a problem for
a plain recursion into triples. Values \(1,1,-2\) on each
bottom triple leave at most one incomplete triple in any
prefix. We insert a new item at every internal node.

Use blocks of sizes \(n_0=1\) and
\(n_j=3n_{j-1}+1=(3^{j+1}-1)/2\).
In a block of size \(n_j\), place one item \(s\) and three
subblocks \(A,B',C\) of size \(n_{j-1}\) in the following three orders.
\[
 \begin{array}{ccccc}
 1 & s & A & B' & C\\
 2 & C & A & B' & s\\
 3 & B'& s & C & A
 \end{array}
\]
Inside every subblock continue with the same row of the
rule. Take the largest \(n_j\le N\) and place any leftover
items last.

Write \(D_*\) for the maximum absolute prefix sum.
On a block \(Q\) let \(P_i(Q)\) be the sum before \(Q\)
in order \(i\) and \(T(Q)\) its total. Take
\[
 w_1=1,\qquad w_2=w_3=(1+\sqrt2)/2,\qquad W_0=2+\sqrt2,\qquad
 Z(Q)=\sum_i w_i(2P_i(Q)+T(Q)).
\]
The two endpoint prefixes give \(|Z(Q)|\le2W_0D_*\).
With subblock totals \(a,b,c\) and item value \(s\), the
increments of \(Z\) on descent to the three children are
\[
       s-b+\sqrt2 c,\qquad a-c-\sqrt2 s,\qquad
                              b+s-\sqrt2 a .
\]
Their scalar product with \((1,\sqrt2,1)\) vanishes.
The middle increment has absolute value at least
\(1/(3M+1)\). Indeed for an integer \(p\) nearest to
\(\sqrt2 s\), the nonzero integer \(p^2-2s^2\) has
absolute value at least one and \(|p|+\sqrt2|s|\le3M+1\).
At least one increment is therefore at least
\(1/(2(3M+1))\). Descending to such a child at every step
gives \(4W_0D_*\ge j/(2(3M+1))\), as required.
\end{proof}

\subsection{Three edges at a vertex}
Let \(x_i(c)\) be the rank of color \(c\) in order \(i\)
of Lemma~\ref{lem:perms}. In a simplex numbered from 0
to \(h-1\) place \(B-1\) points of each color at each
of \(0,1,2,3\), and \(B\) at every other vertex.
For \(i=1,2,3\) add a point \(p_i\) on edge \(0i\)
with barycentric ratio \(1:K_0^{2x_i(c)}\), where \(K_0>h\).
For order \(i\) and threshold \(0\le t\le N\) use
\eqref{eq:lower-test} with
\[
 u_0=K_0^{2t+1},\qquad u_i=1,\qquad
 u_j=K_0^{2N+2}\quad(j\ne0,i).
\]
As before the largest weighted coordinate is the only
one above the mean. At \(t=0\) each \(p_i\) wins row \(i\),
and 0 is light. At \(t>0\) the sole change on a color of
rank \(x_i(c)\le t\) is the transfer of \(p_i\) to row 0,
making \(i\) light. All other colors keep their marks.

Fix a partition. For one color denote its bijection from
the indexed point roles to the part labels by \(\pi\).
Use full permutations \(\sigma\in\mathfrak S_r\) of the part
labels, indexed from 0, retaining the first \(h\) entries as
the row injection. This repeats each injection \((r-h)!\)
times. Let \(M_0(\pi,\sigma)\) be the initial miss indicator
and \(M_i(\pi,\sigma)\) the miss indicator after transferring
\(p_i\). With \(\Delta=qN-D(X,\pi_{\rm all})\) for the
entire partition, the averaging argument of
\eqref{eq:range} gives
\begin{equation}\label{eq:star}
 \left|\sum_{x_i(c)\le t}
      \big(M_i(\pi_c,\sigma)-M_0(\pi_c,\sigma)\big)\right|
             \le r!\Delta .
\end{equation}
For each order this controls a different function of the
color. The next lemma supplies a single function for all
three orders.

\begin{lem}\label{lem:shared}
There are integers \(a_{i,\sigma}\), depending only on \(h,B\),
and an integer-valued function \(g\) on the bijections such
that, for every \(\pi\),
\[
       \sum_\sigma a_{i,\sigma}
            (M_i(\pi,\sigma)-M_0(\pi,\sigma))
                       =g(\pi)\ne0\qquad(i=1,2,3).
\]
\end{lem}

\subsection{Alternating three part labels}
Work in \(\Q^r\) with the standard basis \(e_j\) indexed by
the part labels. Write juxtaposition for exterior product.
For a marking with light row \(\ell\), let \(X_a\) be the
indicator vector of labels assigned to points in row \(a\).
They are nonempty disjoint blocks with \(\sum_a X_a=\one\).
For an ordered triple of distinct rows \(I=(i,j,k)\) put
\[
 X_I=X_iX_jX_k,\qquad \partial X_I=X_jX_k-X_iX_k+X_iX_j .
\]
In the third exterior power of \(\Q^r/\langle\one\rangle\)
form the vector
\[
   T_\ell(I)=-\left[\sum_{\sigma\in\mathfrak S_r}
             M_\ell(\pi,\sigma)
               e_{\sigma(i)}e_{\sigma(j)}e_{\sigma(k)}\right],
\]
where brackets denote the quotient map. Coordinates in
this quotient can be computed by subtracting the final
coordinate from every other coordinate of each vector and
dropping the last. Hence this operation is integral.
We also use \(X_a\) for its class in the quotient.
The sole linear relation there, up to scaling, is
\(\sum_a X_a=0\).

If \(j\) positions out of \(v\) each forbid \(B\) distinct
labels, with disjoint forbidden sets, the number of allowed
permutations is
\[
             H(j,v)=\sum_{a=0}^j(-1)^a\binom ja B^a(v-a)!.
\]
Set \(n=h-4\), and define
\[
 A=H(h-3,r-3),\quad U=H(n,r-4),\quad
 W=\begin{cases}H(n-1,r-5)&n>0,\\0&n=0.\end{cases}
\]
The indicated counts are positive whenever the corresponding
\(H\) occurs, by the matching argument of Lemma~\ref{lem:tight}.
For \(n>0\), assigning a first restricted position in \(U\)
gives \(r-4-B\) choices. Each can only relax the remaining
restrictions, so
\[
             U\ge(r-4-B)W=(B(n+3)-5)W>nW .
\]
Put \(\alpha=A+4U+3W\) and \(\beta=A+3U\).

\begin{lem}\label{lem:alternating}
Using the actual \(X_a\) for the marking in question,
\begin{equation}\label{eq:exterior}
 T_\ell(I)=
  \begin{cases}
    \beta X_I,&\ell\in I,\\
    \alpha X_I+W X_\ell\partial X_I,&\ell\notin I .
  \end{cases}
\end{equation}
\end{lem}
\begin{proof}
Before counting completions of the three selected positions,
their alternating sum of allowed triples in the full space is
\[
  (\one-X_i)(\one-X_j)(\one-X_k)=
                    \one\,\partial X_I-X_I .
\]
The value is zero on two labels from the same row. Triples
from exactly the three designated rows give \(2X_I\).
Those from two designated rows and one outside row give
\(\one\,\partial X_I-3X_I\). The completion count depends
on the set of three labels, independently of their order.

When \(\ell\in I\) these two classes of terms have completion
counts \(A\) and \(A+U\). For the latter count one outside
row loses a forbidden label, and using the newly allowed
label leaves \(U\) completions. When \(\ell\notin I\), the
first class has count \(A+U\). The second has \(A+2U+W\)
if the outside row differs from \(\ell\), since two
distinct restrictions relax by one each. The cases using
both new options contribute \(W\). If the outside row
is \(\ell\), the same row loses two prohibitions instead,
giving \(A+2U\). For \(h=4\) only this last possibility
occurs in the second class when \(\ell\notin I\).
Thus the two raw sums, respectively, are
\begin{align*}
 &2A X_I+(A+U)(\one\,\partial X_I-3X_I),\\
 &2(A+U)X_I+(A+2U+W)(\one\,\partial X_I-3X_I)
                                     -W X_\ell\partial X_I.
\end{align*}
Taking the quotient and the negative proves the formulas.
\end{proof}

\subsection{Cancellation of the transferred label}
\begin{proof}[Proof of Lemma~\ref{lem:shared}]
First use the transfer from row 1. Abbreviate
\(T_\ell(i,j,k)\) by \(T_\ell(ijk)\) for single-digit
indices. When \(h=4\), take
\[
              S_\ell=\beta T_\ell(023)+\alpha T_\ell(123).
\]
In each marking \(X_0X_2X_3=-X_1X_2X_3\).
Hence \(S_1=0\) after the transfer, and
\(S_0-S_1=(\alpha^2-\beta^2)X_1X_2X_3\) in the original
vectors. This is nonzero and is unchanged by cyclic
permutation of \(1,2,3\).

Suppose now \(n>0\). In each marking put
\[
 E=X_0,\quad F=X_1,\quad Y=X_2X_3,\quad V=X_3-X_2,\quad
 R=\sum_{j\ge4}X_j,\quad D_*=EFV .
\]
The relation among the \(X_j\) gives
\[
         RY=-EY-FY,\quad ERV=-D_*-2EY,\quad FRV=D_*-2FY.
\]
Take
\[
       p=hW\beta,\qquad z=(U+4W)\beta,\qquad u=W(U-nW)>0 .
\]
Then \(W(z-p)=\beta u\) and \(hWz=(U+4W)p\).
Use the same combination before and after the transfer. We set
\begin{align*}
 S_\ell={}&pT_\ell(023)+(p+2u)T_\ell(123)
      +z\sum_{a=4}^{h-1}T_\ell(a,2,3)\\
          &+u\big(T_\ell(013)-T_\ell(012)\big).
\end{align*}
For clarity, the four terms before their scalar multipliers
have the following coefficients when row 1 is light.
They follow from \eqref{eq:exterior} and the three identities
above.
\[
\begin{array}{lrrr}
\toprule
        & EY & FY & D_*\\
\midrule
 T_1(023)&\alpha&W&W\\
 T_1(123)&0&\beta&0\\
 \sum_{a\ge4}T_1(a,2,3)&-\alpha&-\alpha+(n+2)W&-W\\
 T_1(013)-T_1(012)&0&0&\beta\\
\bottomrule
\end{array}
\]
Multiplication gives \(S_1=\alpha(p-z)(E+F)Y\).
Both \(E+F\) and \(Y\) are unchanged by the transfer.
To compute the table for light row 0, exchange the first
two row indices and \(E,F\), sending \(D_*\) to \(-D_*\).
In the initial vectors this gives
\[
     S_0-S_1=2u\{\alpha FY-(\beta-W)(EY-D_*)\}
       =2u\{\alpha X_1X_2X_3-(\beta-W)X_0\partial X_{(1,2,3)}\}.
\]
The expression is invariant under cycling \(1,2,3\).
Since \(h\ge5\), the four initial vectors \(X_0,\ldots,X_3\)
are independent in the quotient. The coefficient of
\(X_1X_2X_3\) proves nonvanishing.

In both cases cycling gives the same nonzero integral vector
\(G(\pi)\) for each transfer. By the sign convention for \(T\)
each coordinate is a fixed integral linear combination of
the differences \(M_i-M_0\). To get a scalar, let \(H_0\)
bound the absolute values of all the coordinates over the
finitely many bijections, and take an integer \(b>2H_0+1\).
Set \(g(\pi)=\sum_{j\ge1} b^{j-1}G_j(\pi)\), using the
coordinates in a fixed order. Its highest nonzero term
dominates all preceding terms. This gives the required
integer coefficients.
\end{proof}

Let \(M=\max_\pi |g(\pi)|\). From \eqref{eq:star} and
Lemma~\ref{lem:shared}, all three orders have all prefix
sums of \(g(\pi_c)\) bounded in modulus by
\(r!\Delta\max_i\sum_\sigma |a_{i,\sigma}|\).
Lemma~\ref{lem:perms} forces \(\Delta\gg_{r,d}\log N\).
All signs remain strict after a sufficiently small
general-position perturbation. This proves the last
lower bound needed for Theorem~\ref{thm:loss}.

\section{A lower bound without the ternary counting theorem}
\label{sec:weak}
Here is an independent proof of the weaker bound
\(G\gg_{r,d}(\log N)^{s-1}\) for \(1\le k\le h-2\).
It uses the barrier argument of Spielman and Srivastava
\cite{Spielman}. We give the details to identify exactly
where the additional half power in Theorem~\ref{thm:loss}
enters.

\begin{lem}\label{lem:restricted}
Let \(U\) be a real \(l\)-by-\(M\) matrix with orthonormal
rows. If \(N\le l/8\), one can select \(N\) columns with
smallest singular value at least \(\sqrt{l/(8M)}\).
\end{lem}
\begin{proof}
Write \(u_j\) for the columns, so \(\sum_j u_j u_j^{\mathsf T}=I\).
After \(t\) choices let \(S\) be the sum of their outer
products and \(b=b_t=l/(4M)-t/M\). Maintain that \(S\)
has rank \(t\), its positive eigenvalues exceed \(b\), and
\[
             \Phi(S,b)=\tr\big((S-bI)^{-1}\big)\le-4M .
\]
This holds at \(t=0\). For \(t<N\) put
\(b'=b_{t+1}\), \(R=(S-b'I)^{-1}\) and
\(\delta=\Phi(S,b)-\Phi(S,b')>0\).
Eigenvalue by eigenvalue, \(\tr R^2\le2M\delta\).
For a positive eigenvalue the factor \(M\) suffices, and
on the nullspace the extra ratio is \(b/b'\le2\).
Consequently
\[
   \sum_j u_j^{\mathsf T}(R+R^2/\delta)u_j
      =\Phi(S,b')+\tr R^2/\delta\le-2M.
\]
Some column \(u\) has summand less than \(-1\). It lies
outside the previous span since \(R\) is positive there.
By the determinant lemma, \(1+u^{\mathsf T}Ru<0\)
reverses the determinant sign at \(b'\). A positive rank-one
update can increase the number of positive eigenvalues by
at most one. It therefore increases this number by exactly
one. The new potential is
\[
       \Phi(S,b')-\frac{u^{\mathsf T}R^2u}{1+u^{\mathsf T}Ru}
                    <\Phi(S,b')+\delta=\Phi(S,b).
\]
This completes the induction since \(b_N\ge l/(8M)\).
\end{proof}

Let \(T\) be the \(n\)-by-\(n\) lower triangular matrix of
ones on and below the diagonal. The anchored incidence
matrix of the grid is \(A=T^{\otimes s}\) of order \(M=n^s\).
The tridiagonal matrix \((T^{-1})^{\mathsf T}T^{-1}\)
has diagonal \(2,\ldots,2,1\) and neighboring entries \(-1\).
Substituting the vectors with coordinates
\(\sin(i(2j-1)\pi/(2n+1))\), \(1\le i\le n\), gives
\[
     \sigma_j(T)=
        \left(2\sin\frac{(2j-1)\pi}{4n+2}\right)^{-1}
                            \ge\frac{n}{\pi j}.
\]
For each normalized sine vector \(u_j\) above, the corresponding
right singular vector is \(T^{\mathsf T}u_j/\sigma_j(T)\).
Take the tensor products of these right singular vectors for indices
\(j_1\cdots j_s\le n\). Their singular values are at least
\(M/(\pi^s n)\), and their number satisfies
\(l\ge c_s n(\log n)^{s-1}\). Indeed restrict the first
\(s-1\) indices to \(n^{1/(s-1)}\) or less and count at least
\(n/(2j_1\cdots j_{s-1})\) choices for the last index.

Take \(n=\lceil C_s N/(\log N)^{s-1}\rceil\) with \(C_s\)
large enough that \(l\ge8N\) for large \(N\).
Use the selected right singular vectors as rows of \(U\)
in Lemma~\ref{lem:restricted}. On the resulting \(N\) grid
points take any \(N\)-by-\(J\) matrix \(W\) of nonzero ternary
rows and extend it by zero rows to \(\widetilde W\).
Projection onto the chosen singular vectors gives
\[
       \norm{A\widetilde W}_{\mathrm F}\ge
       \frac{M}{\pi^s n}\sqrt{\frac{l}{8M}}\,
                           \norm W_{\mathrm F}.
\]
Since \(\norm W_{\mathrm F}\ge\sqrt N\), division by
\(\sqrt{MJ}\) gives a matrix entry of modulus
\(\gg_{s,J}(\log N)^{s-1}\). Break coordinate ties arbitrarily
into ranks, keeping every original grid prefix available.
This proves \eqref{eq:box} with exponent \(s-1\).
The rest of Section~\ref{sec:lower} applies without change.

\subsection*{Further questions}
For \(d=2,\ k=2\) the finite strict inequality leaves open
whether \(G\) is bounded. The three-edge construction needs
four simplex vertices. For \(2\le k\le h-2\) the exponents
differ by one half. Here more than one row is heavy, and the
common order in Section~\ref{sec:one} does not follow from
a single mobile point. In the planar four-point case the bounds
differ by one full logarithmic power. Even where the powers
agree, the leading constant of the loss remains undetermined.
For unrestricted assignments it would be useful to evaluate
\(\theta\) beyond the line and to decide whether \(\theta>q\)
for all remaining pairs \((r,d)\).

\subsection*{Finite checks}
The supplementary files contain 24 finite checks and their
outputs. In the \texttt{anc} directory, run
\texttt{python3 -B verify.py} to reproduce them and the opening
permutation counts. The proofs do not rely on these computations.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the Complex Geometry of Integers research program.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the comparison and rounding arguments, the one-color game, the transfer of partial colorings and the deletion constructions and the checks of exceptional cases. They also assisted with literature searches, proof review, verification programs and English drafting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}